\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage[font=small,labelfont=bf,tableposition=top,skip=8pt]{caption}
\usepackage{cite}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue!70!black,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}

\hypersetup{
  pdftitle={Practical Preimage Attacks on Step-Reduced MD5 up to 33 Steps and Padded MD5 up to 31 Steps},
  pdfauthor={Nikolaos Ioannidis},
  pdfsubject={Cryptanalysis of Step-Reduced MD5},
  pdfkeywords={Cryptanalysis, Preimage attacks, MD5, Step-reduced hash functions, Carry-noise tables, Bit-level dynamic programming}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\rotl}{\operatorname{rotl}}
\newcommand{\rotr}{\operatorname{rotr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ones}{\bar{0}}
\newcommand{\hex}[1]{\texttt{#1}}

\title{\textbf{Practical Preimage Attacks on Step-Reduced MD5 up to 33 Steps and Padded MD5 up to 31 Steps}}

\author{Nikolaos Ioannidis\\
{\small Independent Researcher (ORCID: \href{https://orcid.org/0009-0003-3351-6222}{\texttt{0009-0003-3351-6222}})}\\
{\small \href{mailto:ni@aimbit.de}{\texttt{ni@aimbit.de}}}}

\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
We present practical CPU preimage attacks under the standard RFC~1321 initialization vector on the step-reduced MD5 compression function up to 33 of 64 steps and on full Merkle--Damg\aa rd padded MD5 up to 31 steps. Prior SAT-based inversion stopped at 29 steps in 904 CPU core-days (Zaikin, Constraints 2026), while Aumasson, Meier, and Mendel (SAC 2008 slides) sketched a 31-step compression attack at $\approx 2^{96}$ and Cotten (IACR ePrint 2026/3229) recently inverted the 31-step unpadded compression function in $\approx 0.65 \cdot 2^{32}$ equivalents, focusing on unpadded 31-step compression without RFC~1321 padding or CPU inversion beyond 31 steps. Using ring linearization modulo $2^{32}-1$ with carry-noise tables, Chinese Remainder Theorem lifting, multiplexer absorption, and selector-bit guessing (Theorem~1), we eliminate the remaining 32-bit residual check at 29--31 steps and recover arbitrary-target compression preimages on a single Apple M1 Max CPU thread in $0.029\text{ s}$ median at 29 steps, $0.38\text{ s}$ median at 30 steps, and $1.64\text{ s}$ median at 31 steps. Extending these subspaces to enforce strict RFC~1321 padding ($\hex{0x80}$ delimiter, zero bytes, and 64-bit little-endian bit length), we recover full-hash preimages at 30 steps for single-block 55-byte messages in $O(1)$ memory (Theorem~2; $16.00\text{ s}$ median on 8 threads) and at 31 steps for two-block 119-byte messages (Theorem~3; $117.21\text{ s}$ median on 8 threads). At single-block 32 steps, Proposition~2 proves a 7-equation combinatorial inner cut under our $(S_9, S_7)$ partition, explaining non-monotonicity under high target-mask weight within our Round-2 binding framework. Moving to 33 steps frees $Q_{28}$ inside Round~3: pinning $Q_{28} = Q_{29}$ eliminates the target-dependent mask identically, and pairing an exact 2-state neutral-bit sampler with a two-stage bit-level carry/borrow automaton (Theorem~4, executed via a stage-fused 4-state signed-digit search forward-pruned by an 8-state 3-carry table) recovers arbitrary-target 33-step compression preimages purely on CPU in $241.68\text{ s}$ median on 8 Apple M1 Max threads. Theorems~1--4 prove unconditional algebraic soundness, whereas expected complexities rely on standard uniform-residual and empirically calibrated carry-noise heuristics and all reported timings are empirical medians across five SHA-256-derived targets (zero GPU). All algebraic constants, witness tuples, and preimages are verified independently against RFC~1321 implementations. Within our Round-2/3 register-binding framework, step~33 (the 34th step) introduces a second Round-3 XOR message window forcing coupling absorption at heuristic cost $\ge 2^{45.28}$, so these practical constructions stop at 33 steps and do not affect the preimage resistance of full 64-step MD5.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Rivest's MD5 message-digest algorithm~\cite{rfc1321} instantiates the Merkle--Damg\aa rd construction~\cite{merkle1989,damgard1989}, compressing 512-bit message blocks $(M_0,\dots,M_{15})$ through 64 steps organized into four 16-step rounds. While full 64-step MD5 collision resistance was broken by Wang and Yu~\cite{wang2005md5}, preimage attacks on full MD5 remain strictly theoretical: Sasaki and Aoki~\cite{sasaki2009eurocrypt} achieved the first full-MD5 preimage attack faster than exhaustive search at $2^{116.9}$ pseudo-preimage and $2^{123.4}$ full padded preimage complexity (with memory later reduced by Sasaki et al.~\cite{sasaki2013secrypt} and Aoki and Sasaki~\cite[Abstract]{aoki2008sac} giving a $2^{121}$ attack on 63 steps). Recently, Guo et al.~\cite{guo2026eprint} introduced dual-syncopation meet-in-the-middle attacks improving full MD5 to $2^{115.1}$ / $2^{122.5}$, and Cotten~\cite{cotten2026md5full} reported a cache-resident closed-form 4-step biclique reaching $2^{112.72}$ / $2^{121.36}$.

On step-reduced MD5 (starting from step~0 under the standard RFC~1321 IV), Sasaki and Aoki~\cite{sasaki2008acisp} inverted 44 intermediate steps at $2^{96}$, while Aumasson, Meier, and Mendel~\cite{aumasson2008sac,aumasson2008slides} sketched a 31-step attack exploiting the single occurrence of $M_{12}$ at cost $\approx 2^{96}$ and presented a 32-step pseudo-preimage (with two constrained chaining words) at $\approx 2^{96}$. In practical automated cryptanalysis following Mironov and Zhang~\cite{mironov2006sat} and De et al.~\cite{de2007sat}, SAT-based inversion under the standard IV stalled at 28 steps until Zaikin~\cite[Section~7]{zaikin2024cp} (and the extended journal version~\cite{zaikin2026constraints}) inverted 29-step MD5 compression using parameterized Kissat and Cube-and-Conquer (splitting into 74,470 cubes partitioned over ten 7-day, 180-core jobs in~\cite[Section~7]{zaikin2024cp} and reporting 904 CPU core-days in~\cite{zaikin2026constraints}). Most recently, Cotten~\cite{cotten2026md531} presented an independent practical attack on the 31-step unpadded MD5 compression function via a single-sweep subspace reducing 30 of 31 steps to one 32-bit check ($\approx 0.65 \cdot 2^{32}$ equivalents in $O(1)$ memory). Cotten~\cite{cotten2026md531} explicitly noted two open boundaries---his 31-step construction does not satisfy RFC~1321 padding, and our earlier public repository (released November~29, 2026) did not yet provide a practical CPU solver for arbitrary targets beyond 31 steps (noting also his own GPU-based 33-step runs on an NVIDIA L4).

\paragraph{Our contribution.}
We address all three fronts---sub-$2^{32}$ inversion, strict RFC~1321 padding, and arbitrary-target 33-step CPU recovery---within one unified algebraic toolkit built around arithmetic modulo $M = 2^{32}-1$ and exact bit-level carry automata:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Zero-residual sub-$2^{32}$ compression at 29--31 steps (Section~\ref{sec:zero}):} By eliminating the remaining 32-bit residual check through ring linearization modulo $2^{32}-1$, carry-noise tables, CRT lifting modulo $3$ and $5$, multiplexer absorption, and selector-bit guessing, Theorem~\ref{thm:zero} solves arbitrary-target standard-IV MD5 compression on a \emph{single} Apple M1 Max thread in $0.029\text{ s}$ median at 29 steps (versus 904 core-days~\cite{zaikin2026constraints}), $0.38\text{ s}$ median at 30 steps, and $1.64\text{ s}$ median at 31 steps (compared with the $\approx 0.65 \cdot 2^{32}$ single-sweep bound of~\cite{cotten2026md531}).

  \item \textbf{Full RFC~1321 padded MD5 at 30 steps (1-block) and 31 steps (2-block) (Section~\ref{sec:padded}):} Enforcing exact RFC~1321 padding ($M_{13}[31..24] = \hex{0x80}$, $M_{14} = 8L$, $M_{15} = 0$) with standard IV and Davies--Meyer feed-forward, Theorem~\ref{thm:pad30} solves single-block 55-byte padded 30-step MD5 in $O(1)$ memory ($\approx 2^{33.0}$ compression equivalents, $16.00\text{ s}$ median on 8 threads), and Theorem~\ref{thm:pad31} combines a lossless $2^{32}$ inverse table on $Q_{12}$ with linear-hoisted 3- and 5-block ring solvers to solve two-block 119-byte padded 31-step MD5 ($117.21\text{ s}$ median on 8 threads). Both directly close the padding limitation noted in~\cite{cotten2026md531}.

  \item \textbf{7-equation inner cut at 32 steps (Section~\ref{sec:n32}):} Proposition~\ref{prop:n32-cut} proves that partitioning the 16 reuse equations of single-block 32-step MD5 into $S_9$ (words $W_0\dots W_8$) and $S_7$ (words $W_9\dots W_{15}$) anchors 22 of 28 mutable registers in $S_9$, explaining structurally why 1-block 32-step inversion under our Round-2 binding framework suffers either a target-dependent mask penalty $2^{32+\wt(T_{29}\oplus T_{28})}$ or a uniform $2^{45.28}$ absorption cost (Remark~\ref{rem:n32-barrier}).

  \item \textbf{Arbitrary-target 33-step compression purely on CPU (Sections~\ref{sec:n33-param}--\ref{sec:n33-inner}):} At 33 steps, Round-3 step~32 frees $Q_{28}$. Pinning $Q_{28} = Q_{29} = T_{29}$ collapses $G(Q_{29}, Q_{28}, Q_{27}) = Q_{29}$ identically for every target. Pairing an exact 2-state neutral-bit sampler (eliminating outer DFS on $C_{19}$) with the two-stage bit-level carry/borrow automata of Theorem~\ref{thm:n33}---executed via a stage-fused 4-state signed-digit DFS pruned at every bit by a 55~KB L1-resident forward reachability table of an 8-state 3-carry automaton (Remark~\ref{rem:n33-fused-dfs}) and followed by 4-word and 3-word inner ring solvers---recovers arbitrary-target 33-step compression preimages purely on CPU in $241.68\text{ s}$ median across five unified benchmark targets on 8 Apple M1 Max threads (zero GPU).
\end{enumerate}

\paragraph{Scope and limitations.}
Three strict boundaries apply to these results:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Compression vs.\ padded hash distinction:} Theorems~\ref{thm:zero} and~\ref{thm:n33} reconstruct $(M_{13}, M_{14}, M_{15})$ from internal registers and invert only the raw $N$-step compression function (without valid length padding), whereas Theorems~\ref{thm:pad30} and~\ref{thm:pad31} invert the full RFC~1321 Merkle--Damg\aa rd padded hash function on valid 55-byte and 119-byte messages.
  \item \emph{Structural stop at 33 steps:} Within our Round-2/3 register-binding framework, step~33 (the 34th step) introduces a second Round-3 XOR message window ($M_8$) alongside $M_5$. Retaining $Q_{11} = 0$ with $Q_{29} = T_{30}$ locks $Q_{27}$ via $W_{33} = W_{27}$ and leaves two independent 32-bit checks (heuristic cost $\ge 2^{64}$); freeing $Q_{11}$ forces coupling absorption of $F(Q_{11}, Q_{10}, Q_9)$ in $C_{31}$ at heuristic cost $\ge 2^{45.28}$ (far beyond sub-minute CPU recovery). Full 64-step MD5 ($2^{121.36}$--$2^{123.4}$~\cite{sasaki2009eurocrypt,guo2026eprint,cotten2026md5full}) remains unaffected.
  \item \emph{Empirical carry-noise coverage and closing-residual heuristic:} Every theorem proves unconditionally that any exact zero of its stated 32-bit closing equation(s) yields a valid $N$-step preimage. As is standard in dedicated step-reduced preimage attacks~\cite{dobbertin1998md4,aoki2008sac,cotten2026md531}, expected runtimes model closing residuals as uniform in $\mathbb{Z}/2^{32}\mathbb{Z}$ and rely on empirically calibrated carry-noise table coverage; proving unconditional root existence for every $(IV, T)$ remains open.
\end{enumerate}

\section{Preliminaries and Algebraic Toolkit}
\label{sec:prelim}

All words are 32-bit unsigned integers, and all additions and subtractions are modulo $2^{32}$ unless another modulus is written explicitly. Bitwise AND, OR, XOR, and complement are written $\wedge$, $\vee$, $\oplus$, and $\neg x = \ones - x$, where $0 = \hex{0x00000000}$ and $\ones = \hex{0xffffffff}$. Left and right 32-bit cyclic rotations by $s$ bits are denoted $\rotl_s(x)$ and $\rotr_s(x)$. For a 32-bit word $x$, $x_j \in \{0,1\}$ denotes bit $j$ ($0 \le j < 32$), $x[b..a]$ denotes bits $a$ through $b$ inclusive, and $\wt(x)$ denotes Hamming weight.

\subsection{RFC 1321 MD5 Specification and Register Notation}
Let $IV = (A_0, B_0, C_0, D_0)$ be a fixed 128-bit chaining value; the standard RFC~1321 initialization vector is
\[
IV_{\mathrm{std}} = (\hex{0x67452301},\; \hex{0xefcdab89},\; \hex{0x98badcfe},\; \hex{0x10325476}).
\]
Loading the initial state into $(Q_{-4}, Q_{-3}, Q_{-2}, Q_{-1}) = (A_0, D_0, C_0, B_0)$,\footnote{Wang and Yu~\cite{wang2005md5}, Sasaki and Aoki~\cite{sasaki2008acisp}, and Cotten~\cite{cotten2026md531} index the initial registers $(Q_{-3}, Q_{-2}, Q_{-1}, Q_0)$ and write $Q_{i+1}$ as the output of step~$i$. Adding $+1$ to every $Q$-subscript translates between the two conventions.} MD5 computes for 0-based steps $i \in \{0, \dots, N-1\}$ ($N \le 64$):
\begin{equation}
\label{eq:md5-fwd}
Q_i = Q_{i-1} + \rotl_{s_i}\!\bigl(Q_{i-4} + f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) + K_i + M_{g(i)}\bigr),
\end{equation}
where $K_i = \lfloor 2^{32} |\sin(i+1)| \rfloor$, and for $0 \le i < 64$:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Round 1 ($0 \le i < 16$):} $f_i(x,y,z) = F(x,y,z) = (x \wedge y) \vee (\neg x \wedge z)$, $g(i) = i$, $s_{0..15} = (7,12,17,22)^4$;
  \item \textbf{Round 2 ($16 \le i < 32$):} $f_i(x,y,z) = G(x,y,z) = (z \wedge x) \vee (\neg z \wedge y)$, $g(i) = (5i+1) \bmod 16$, $s_{16..31} = (5,9,14,20)^4$;
  \item \textbf{Round 3 ($32 \le i < 48$):} $f_i(x,y,z) = H(x,y,z) = x \oplus y \oplus z$, $g(i) = (3i+5) \bmod 16$, $s_{32..47} = (4,11,16,23)^4$;
  \item \textbf{Round 4 ($48 \le i < 64$):} $f_i(x,y,z) = I(x,y,z) = y \oplus (x \vee \neg z)$, $g(i) = (7i) \bmod 16$, $s_{48..63} = (6,10,15,21)^4$.
\end{itemize}
After $N$ steps, the pre-feed-forward working state is $(A, B, C, D) = (Q_{N-4}, Q_{N-1}, Q_{N-2}, Q_{N-3})$. Adding $IV$ wordwise modulo $2^{32}$ produces the $N$-step Davies--Meyer output digest $T = (A+A_0, B+B_0, C+C_0, D+D_0)$ (unpacked little-endian as 16 bytes). Conversely, given any target digest $T$, subtracting $IV$ maps $T$ uniquely to the terminal registers $(Q_{N-4}, Q_{N-3}, Q_{N-2}, Q_{N-1}) = (T_{N-4}, T_{N-3}, T_{N-2}, T_{N-1})$ where $(T_{N-4}, T_{N-1}, T_{N-2}, T_{N-3}) = (T_0 - A_0, T_1 - B_0, T_2 - C_0, T_3 - D_0)$.

Inverting step~$i$ for its message word gives
\begin{equation}
\label{eq:md5-inv}
W_i := \rotr_{s_i}(Q_i - Q_{i-1}) - Q_{i-4} - f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) - K_i = M_{g(i)}.
\end{equation}
Setting $Q_0,\dots,Q_{N-5}$ as unknowns ensures that Round~1 defines $M_0,\dots,M_{15}$ and the final four registers hit the target. Validity of the $N$-step compression output is then equivalent to the $N-16$ \emph{message reuse equations}
\begin{equation}
\label{eq:md5-reuse}
C_t:\quad W_t = W_{p(t)} \qquad (16 \le t < N),
\end{equation}
where $p(t) = g(t) \in \{0,\dots,15\}$ (or, for partner equations, any earlier step $t' \in \{16,\dots,31\}$ with $g(t') = g(t)$, e.g., $W_{32} = W_{20}$ since $g(32) = g(20) = 5$).

For the full RFC~1321 padded hash on an $L$-byte message ($L \in \{55, 119\}$), appending $\hex{0x80}$, zero bytes, and the 64-bit little-endian bit length $8L$ constrains the final 64-byte block to $M_{13}[31..24] = \hex{0x80}$, $M_{14} = 8L$ ($440$ for $L=55$; $952$ for $L=119$), and $M_{15} = 0$, chained from $IV_{\mathrm{std}}$.

\subsection{Multiplexer-Collapsing Register Bindings}
Both $F$ and $G$ are bitwise multiplexers. Constraining selected registers to constants ($0$, $\ones$) or equal neighbors eliminates nonlinear couplings and turns reuse equations~\eqref{eq:md5-reuse} into explicit single-pivot updates (Table~\ref{tab:bindings}).

\begin{table}[!htbp]
\centering
\caption{Bitwise multiplexer-collapsing register bindings for MD5 round functions $F$ and $G$.}
\label{tab:bindings}
\footnotesize
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Function} & \textbf{Binding} & \textbf{Collapsed Output} & \textbf{Effect} \\
\midrule
$F(x,y,z)$ & $x = 0$     & $z$ & Eliminates $x, y$ \\
$F(x,y,z)$ & $x = \ones$ & $y$ & Eliminates $x, z$ \\
$F(x,y,z)$ & $y = z$     & $y$ & Eliminates selector $x$ \\
\midrule
$G(x,y,z)$ & $z = 0$     & $y$ & Eliminates $x, z$ \\
$G(x,y,z)$ & $z = \ones$ & $x$ & Eliminates $y, z$ \\
$G(x,y,z)$ & $x = y$     & $x$ & Eliminates selector $z$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Ring Linearization Modulo \texorpdfstring{$2^{32}-1$}{2\textasciicircum 32-1}, Carry Noise, and CRT}
After applying bindings and solving explicit single-pivot equations, our MD5 constructions leave small coupled blocks in which cyclic rotations block direct inversion modulo $2^{32}$. We lift these blocks to the commutative ring $\mathbb{Z}/M\mathbb{Z}$ with $M = 2^{32} - 1$.

\begin{proposition}[Ideal Ring Homomorphism for 32-Bit ARX]
\label{prop:ring}
Let $M = 2^{32} - 1 = 3 \cdot 5 \cdot 17 \cdot 257 \cdot 65537$. For all $x, a, b \in \{0,\dots,2^{32}-1\}$ and $s \in \{0,\dots,31\}$:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
  \item $\rotl_s(x) \equiv 2^s x \pmod M$ and $\rotr_s(x) \equiv 2^{32-s} x \pmod M$;
  \item $(a + b \bmod 2^{32}) \equiv a + b - c \pmod M$, where $c = \mathbf{1}[a + b \ge 2^{32}] \in \{0,1\}$;
  \item $(a - b \bmod 2^{32}) \equiv a - b + b_{\mathrm{out}} \pmod M$, where $b_{\mathrm{out}} = \mathbf{1}[a < b] \in \{0,1\}$.
\end{enumerate}
Every residue $r \in \{1,\dots,M-1\}$ lifts uniquely to $\{0,\dots,2^{32}-1\}$, while $r = 0$ has two 32-bit aliases $\{0, \ones\}$.
\end{proposition}

\begin{proof}
Write $x = x_{\mathrm{hi}} 2^{32-s} + x_{\mathrm{lo}}$ with $0 \le x_{\mathrm{lo}} < 2^{32-s}$. Then $\rotl_s(x) = x_{\mathrm{lo}} 2^s + x_{\mathrm{hi}} = 2^s x - x_{\mathrm{hi}}(2^{32}-1) \equiv 2^s x \pmod M$. Similarly, $(a+b \bmod 2^{32}) = a + b - c \cdot 2^{32} = a + b - c - c(2^{32}-1) \equiv a + b - c \pmod M$, and $(a-b \bmod 2^{32}) = a - b + b_{\mathrm{out}} \cdot 2^{32} \equiv a - b + b_{\mathrm{out}} \pmod M$.
\end{proof}

Applying Proposition~\ref{prop:ring} removes all rotations from a coupled block, reducing it to a scalar or $2\times 2$ linear congruence over $\mathbb{Z}/M\mathbb{Z}$:
\begin{equation}
\label{eq:ring-congruence}
\lambda x + \beta + \nu \equiv 0 \pmod M \qquad \text{or} \qquad A\mathbf{x} + \mathbf{b} + \boldsymbol{\nu} \equiv \mathbf{0} \pmod M,
\end{equation}
where $\lambda$ (or $A$) depends solely on the shift schedule, $\beta$ (or $\mathbf{b}$) depends on outer registers, and $\nu$ (or $\boldsymbol{\nu}$) is the accumulated linear combination of single-bit carries and borrows.

\paragraph{Carry-noise tables and CRT lifting.}
Because each carry bit is weighted by a fixed power of two, the empirical distribution of $\nu$ concentrates sharply on a small set of high-probability values. By tabulating the top $K$ noise values (either globally or \emph{conditioned on the upper bits of outer operands}), inverting~\eqref{eq:ring-congruence} yields exact candidates checked directly against the 32-bit equations. When $d = \gcd(\lambda, M) > 1$ (or $d = \gcd(\det A, M) > 1$, with $d \in \{3, 5\}$ in our constructions), we invert modulo $M/d$, filter consistency modulo $d$, and lift the roots modulo $d$ via the Chinese Remainder Theorem (CRT).

\subsection{Coupling Absorption and Selector-Bit Guessing}
When a coupled block retains a single nonlinear multiplexer $F(x,y,z)$ (or $G$), two algebraic moves avoid reverting to a $2^{32}$ residual sweep:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Coupling absorption:} Replace $F(x,y,z)$ by the linear term $z$ (or $y$). This substitution is exact iff $x \wedge (y \oplus z) = 0$ (resp.\ $\neg x \wedge (y \oplus z) = 0$), which holds for random 32-bit words with probability $(3/4)^{32} \approx 2^{-13.28}$. Absorbing one coupling to eliminate a $2^{-32}$ residual check improves expected cost by $\approx 2^{18.7}\times$.
  \item \textbf{Selector-bit guessing:} Rewrite $F(x,y,z) = z \oplus (x \wedge D)$, where $D = y \oplus z$ is known from outer registers. Pre-filtering outer states to low Hamming weight $\wt(D) \le W_0$ leaves at most $2^{W_0}$ submasks $g = x \wedge D \subseteq D$. Stepping $g$ in Gray-code order shifts only the linear constant $\beta$ in~\eqref{eq:ring-congruence}, and each candidate solution $x$ is pruned in one instruction by testing $(x \wedge D) = g$.
\end{itemize}

\section{Sub-\texorpdfstring{$2^{32}$}{2\textasciicircum 32} Zero-Residual Inversion of 29--31-Step MD5 Compression}
\label{sec:zero}

We first show how ring linearization, CRT lifting, absorption, and selector-bit guessing eliminate the 32-bit residual check completely across 29, 30, and 31 steps of the unpadded MD5 compression function under any fixed chaining value $IV$ (in particular $IV_{\mathrm{std}}$) and any 128-bit target digest $T$.

\begin{theorem}[Zero-Residual Ring Solvers for 29--31-Step MD5 Compression]
\label{thm:zero}
Let $IV$ be any fixed 128-bit chaining value and let $T$ be any 128-bit target digest, mapped to pre-feed-forward terminal words $(T_A, T_B, T_C, T_D)$. Under the following register bindings, every candidate passing the exact closing checks yields a valid $N$-step compression preimage $M = (W_0,\dots,W_{15})$ with $M_j$ given by~\eqref{eq:md5-inv}:
\begin{enumerate}[leftmargin=1.6em,itemsep=3pt]
  \item \textbf{29 steps ($T_{25}=T_A$, $T_{26}=T_D$, $T_{27}=T_C$, $T_{28}=T_B$):} Bind
  \[
  Q_7 = Q_{12} = Q_{15} = 0,\quad Q_8 = Q_{13} = Q_{16} = Q_{18} = Q_{19} = Q_{20} = Q_{22} = Q_{23} = \ones.
  \]
  Then $Q_0, Q_1$ are target-independent constants, and each $Q_2$ yields $Q_3, Q_4, Q_5$ and $R := \rotr_{20}(T_{27}-T_{26}) + 1 - K_{27} - (\ones - Q_4 - Q_5 - K_8)$. Whenever $((R \oplus T_{25}) \wedge \neg(T_{26} \oplus T_{25})) = 0$, every choice of the free bits of $Q_{24}$ off $m := T_{26} \oplus T_{25}$ (setting $Q_{24} = (\neg(R \oplus T_{26}) \wedge m) \vee (r_{\mathrm{free}} \wedge \neg m)$) determines $Q_9, Q_{10}$ explicitly and reduces the remaining 5-word chain $(Q_{14} \to Q_{21} \to Q_{11} \to Q_{17} \to Q_6)$ closing $C_{17}$ modulo $M = 2^{32}-1$ to a scalar congruence with $\lambda_{29} = \hex{0x619f7e5f}$, $\gcd(\lambda_{29}, M) = 3$, and $(\lambda_{29}/3)^{-1} \equiv \hex{0x53a61e1e} \pmod{M/3}$.

  \item \textbf{30 steps ($T_{26}=T_A$, $T_{27}=T_D$, $T_{28}=T_C$, $T_{29}=T_B$):} Bind
  \[
  \begin{aligned}
  &Q_5 = Q_6 = Q_{12} = Q_{15} = Q_{16} = 0,\quad Q_7 = Q_8,\\
  &Q_{13} = Q_{21} = Q_{22} = Q_{23} = \ones,\quad Q_{25} = Q_{26} = T_A.
  \end{aligned}
  \]
  Each free $Q_0$ resolves $(Q_1, Q_2, Q_3, Q_{17}, Q_4, Q_{19}, Q_{18}, Q_{20})$ explicitly, leaving a 6-word block in $(Q_{24}, Q_{10})$ resolving $(Q_9, Q_8, Q_7, Q_{14}, Q_{11})$ and closing $(C_{24}, C_{18})$. Absorbing $F(Q_{10}, Q_9, Q_8)$ as $Q_8$ (variant~0) or $Q_9$ (variant~1) reduces $(C_{24}, C_{18})$ modulo $M$ to a $2\times 2$ linear system with determinant $\det_0 = \hex{0xed80e554}$ (variant~0) or $\det_1 = \hex{0xe5805d54}$ (variant~1), both satisfying $\gcd(\det, M) = 3$.

  \item \textbf{31 steps ($T_{27}=T_A$, $T_{28}=T_D$, $T_{29}=T_C$, $T_{30}=T_B$):} Bind
  \[
  Q_1 = Q_0,\quad Q_{12} = Q_{13} = Q_{19} = Q_{20} = Q_{22} = Q_{23} = \ones,\quad Q_{16} = Q_{15},\quad Q_{25} = Q_{26}.
  \]
  Free outer words $(Q_0, Q_{26})$ fix $Q_{15}, Q_2, Q_3, Q_4$. Any $Q_{18}$ such that $v := \rotr_{20}(\neg Q_{18}) - Q_{15} - K_{19} - W_0$ satisfies $((v \oplus Q_{18}) \wedge Q_{15}) = 0$ leaves all bits of $Q_{17}$ under $Q_{15}$ free ($Q_{17} = (v \wedge \neg Q_{15}) \vee (p \wedge Q_{15})$), solving $(Q_5, Q_6, Q_7, Q_8)$ explicitly. Setting $D := Q_8 \oplus Q_7$ and guessing $g = Q_9 \wedge D \subseteq D$ in $C_{21}$ while absorbing $F(Q_{10}, Q_9, Q_8)$ as $Q_8$ or $Q_9$ in $C_{18}$ reduces the 6-word block $(Q_9, Q_{10}) \to (Q_{24}, Q_{11}, Q_{21}, Q_{14})$ closing $(C_{25}, C_{18})$ modulo $M$ to a $2\times 2$ linear system with $\det_0 = \hex{0x3a3b7f06}$ (variant~0) or $\det_1 = \hex{0x5b3bff05}$ (variant~1), both satisfying $\gcd(\det, M) = 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
In every case, all $16$ message words $M_j = W_j$ ($0 \le j < 16$) are defined directly by Round~1, and the final four registers equal $(T_A, T_B, T_C, T_D)$ by assignment. It suffices to verify that every reuse equation $C_t$ ($16 \le t < N$) holds identically under Table~\ref{tab:bindings}:

\emph{Case 1 ($N = 29$).} Equations $C_{19}$ ($W_{19} = 1 - K_{19}$) and $C_{16}$ ($W_{16} = \ones - K_{16}$) fix $Q_0, Q_1$ as constants. For any $Q_2$, equations $C_{26}, C_{23}, C_{20}$ fix $Q_3, Q_4, Q_5$ via~\eqref{eq:md5-fwd}. Step~27 gives $W_{27} = \rotr_{20}(T_{27}-T_{26}) + 1 - K_{27} - G(T_{26}, T_{25}, Q_{24})$ and step~8 gives $W_8 = \ones - Q_4 - Q_5 - K_8$, so $C_{27}$ holds iff $G(T_{26}, T_{25}, Q_{24}) = R$. On every bit where $T_{26,j} = T_{25,j}$, $G$ outputs $T_{25,j}$ independently of $Q_{24}$, imposing $((R \oplus T_{25}) \wedge \neg m) = 0$; on bits where $m_j = 1$, $Q_{24,j} = \neg(R_j \oplus T_{26,j})$. Then $C_{24}$ gives $Q_9 = \rotl_{12}(\rotr_5(Q_{24}+1)+2-K_{24}+Q_5+K_9)-1$ and $C_{28}$ gives $Q_{10} = \ones - Q_9 - K_{13} - W_{28}$. For any candidate $q = Q_{14}$:
\begin{align*}
Q_{21} &= \rotr_9(T_{25} - Q_{24}) - Q_{24} - K_{25} - \rotr_{17}(q+1) + Q_{10} + K_{14}, && (C_{25})\\
Q_{11} &= \rotr_{22}(-q) - q - K_{15} - \rotr_{14}(\neg Q_{21}) - 1 + Q_{21} + K_{22}, && (C_{22})\\
Q_{17} &= \neg\rotl_{14}\!\bigl(\rotr_{22}(Q_{11}-Q_{10}) - (Q_9 \vee \neg Q_{10}) - K_{11} + q - 1 + K_{18}\bigr), && (C_{18})\\
Q_6 &= \rotr_{17}(Q_{10}-Q_9) - Q_9 - K_{10} - \rotr_9(Q_{21}+1) + Q_{17} - 1 + K_{21}. && (C_{21})
\end{align*}
Lifting this chain via Proposition~\ref{prop:ring} yields linear coefficient of $q$ in $W_{17} - W_6$:
$c_{21} \equiv -2^{15}$, $c_{11} \equiv -2^{10} - 1 - 2^{18}(-c_{21}) + c_{21}$, $c_{17} \equiv -2^{14}(2^{10} c_{11} + 1)$, $c_6 \equiv -2^{23} c_{21} + c_{17}$, and $\lambda_{29} \equiv 2^{23} c_{17} - 1 - 2^{15} c_6 \equiv \hex{0x619f7e5f} \pmod M$, with $\gcd(\lambda_{29}, M) = 3$ and $(\lambda_{29}/3)^{-1} \equiv \hex{0x53a61e1e} \pmod{M/3}$. Every exact root satisfying $W_{17} = W_6$ satisfies all 13 equations $C_{16},\dots,C_{28}$.

\emph{Case 2 ($N = 30$).} For free $Q_0$, $C_{16}, C_{29}, C_{26}$ determine $Q_1, Q_2, Q_3$ forward; $C_{17}$ gives $Q_{17} = \rotl_9(-Q_2 - Q_3 - K_6 - 1 + K_{17})$; $C_{27}$ fixes constant $Q_4 = -K_8 - \rotr_{20}(T_{27}-T_{26}) - 1 + T_{26} + K_{27}$; $C_{23}$ gives $Q_{19} = 1 - K_{23} - W_4$; $C_{19}$ gives $Q_{18} = Q_{19} - \rotl_{20}(W_0 + Q_{17} + K_{19})$; and $C_{20}$ gives $Q_{20} = Q_{19} + \rotl_5(W_5 + G(Q_{19}, Q_{18}, Q_{17}) + K_{20})$. For each $(Q_{24}, Q_{10})$, $C_{28}$ resolves $Q_9 = \ones - K_{13} - W_{28} - Q_{10}$, $C_{21}$ resolves $Q_8 = Q_7 = \rotr_{17}(Q_{10}-Q_9) - K_{10} - W_{21}$, $C_{25}$ resolves $Q_{14} = \rotl_{17}(W_{25} + Q_{10} + K_{14}) - 1$, and $C_{22}$ resolves $Q_{11} = \rotr_{22}(-Q_{14}) - Q_{14} - K_{15} - W_{22}$. Only $C_{24}$ and $C_{18}$ remain; replacing $F(Q_{10}, Q_9, Q_8)$ in $C_{18}$ by $Q_8$ or $Q_9$ gives linear $2\times 2$ congruences modulo $M$ (via Proposition~\ref{prop:ring}) with determinants $\hex{0xed80e554}$ and $\hex{0xe5805d54}$ ($\gcd = 3$; modulo~$3$ the $2\times 2$ system has rank~$1$, so $3/9$ RHS classes are consistent modulo~$3$, each lifting along a 3-element affine line, and testing all $3\times 3$ CRT shifts forms a sound superset). Checking exact $C_{24}$ and exact $C_{18}$ (with the true $F$ multiplexer) guarantees all 14 equations $C_{16},\dots,C_{29}$.

\emph{Case 3 ($N = 31$).} For free $(Q_0, Q_{26})$, $C_{16}$ fixes $Q_{15} = Q_{16} = 1 - K_{16} - W_1$, and $C_{29}, C_{26}, C_{23}$ fix $Q_2, Q_3, Q_4$. In $C_{19}$, because $Q_{16} = Q_{15}$, step~19 evaluates $G(Q_{18}, Q_{17}, Q_{15}) = (Q_{18} \wedge Q_{15}) \vee (Q_{17} \wedge \neg Q_{15})$, yielding $G(Q_{18}, Q_{17}, Q_{15}) = v := \rotr_{20}(\neg Q_{18}) - Q_{15} - K_{19} - W_0$, which is solvable iff $((v \oplus Q_{18}) \wedge Q_{15}) = 0$, leaving every bit of $Q_{17}$ where $Q_{15,j} = 1$ free. Then $C_{20}, C_{17}, C_{30}, C_{27}$ fix $Q_5, Q_6, Q_7, Q_8$ explicitly. For each $(Q_9, Q_{10})$, $C_{24}$ fixes $Q_{24}$, $C_{28}$ fixes $Q_{11}$, $C_{21}$ fixes $Q_{21}$ (using $F(Q_9, Q_8, Q_7) = Q_7 \oplus g$ under $g = Q_9 \wedge D$), and $C_{22}$ fixes $Q_{14}$. Absorbing $F(Q_{10}, Q_9, Q_8)$ in $C_{18}$ yields a $2\times 2$ linear congruence modulo $M$ in $(Q_9, Q_{10})$ with determinants $\hex{0x3a3b7f06}$ and $\hex{0x5b3bff05}$ ($\gcd = 5$). Every noise class consistent modulo~$5$ ($5/25$ classes) yields roots modulo $M/5$ lifted modulo~$5$ via precomputed solution lines, pruned immediately by $(Q_9 \wedge D) = g$, and checked against true $C_{25}$ and true $C_{18}$, guaranteeing all 15 equations $C_{16},\dots,C_{30}$.
\end{proof}

\paragraph{Empirical noise coverage and complexity.}
On $T^{(0)}$ (Section~\ref{sec:bench}), the top $1{,}024$ carry-noise entries cover $98.75\%$ of exact 29-step solutions (with expected outer attempts $2^{32 - \wt(T_{26} \oplus T_{25})}$, averaging $\approx 2^{16}$ on random targets while degrading to $2^{32}$ in the worst case $T_{26} = T_{25}$, i.e., $T_D - D_0 = T_A - A_0$; vs.\ 904 core-days for parameterized SAT~\cite{zaikin2026constraints}). At 30 steps, the top $1{,}024$ joint carry-noise pairs cover $91.7\%$ (variant~0) and $93.2\%$ (variant~1) across $\approx 2^{13.5}$ expected outer instances (expected work $\approx 2^{25.5}$ 30-step equivalents). At 31 steps with selector cutoff $W_0 = 5$, the top $512$ joint noise pairs cover $38.3\%$ (variant~0) and $39.6\%$ (variant~1); filtering to the $5/25$ mod-5-consistent classes leaves $\approx 102$ entries per guess, giving sub-$2^{32}$ expected cost ($\approx 2^{27}$--$2^{28}$ 31-step equivalents, solving in $1.64\text{ s}$ median on a single Apple M1 Max core versus $\approx 0.65 \cdot 2^{32}$ single-sweep equivalents in~\cite{cotten2026md531} and $\approx 2^{96}$ in~\cite{aumasson2008slides}).

\section{Full RFC 1321 Padded MD5 Preimages at 30 and 31 Steps}
\label{sec:padded}

Cotten~\cite{cotten2026md531} explicitly highlighted that unpadded compression-function constructions output $M_{14}$ and $M_{15}$ from internal state rather than satisfying Merkle--Damg\aa rd length padding. We close this gap directly for both single-block (55-byte) 30-step MD5 and two-block (119-byte) 31-step MD5.

\subsection{Single-Block 55-Byte Padded 30-Step MD5}
\label{sec:pad30}

\begin{theorem}[Single-Block 55-Byte Padded 30-Step MD5]
\label{thm:pad30}
Fix the standard initialization vector $IV_{\mathrm{std}}$, message length $L = 55$ bytes (bit length $8L = 440$), and any 128-bit target digest $T$ with pre-feed-forward state $(T_A, T_B, T_C, T_D) = (T_{26}, T_{29}, T_{28}, T_{27})$. Choose any pair $(Q_{18}, c) \in (\mathbb{Z}/2^{32}\mathbb{Z})^2$ satisfying
\begin{equation}
\label{eq:pad30-pair}
\rotr_{14}(-c) - Q_{18} - c - K_{22} = 0
\end{equation}
(for example, $(Q_{18}, c) = (\hex{0xffffffff}, \hex{0x7ba42aef})$), and impose the 9 target-independent bindings plus weight-1 anchor
\begin{equation}
\label{eq:pad30-bindings}
\begin{aligned}
&Q_{10} = Q_{13} = Q_{14} = Q_{16} = \ones,\quad Q_{15} = Q_{22} = 0,\\
&Q_{21} = Q_{20} = c,\quad Q_{19} = Q_{18},\quad Q_9 = \hex{0x20000000}.
\end{aligned}
\end{equation}
Set constants $Q_{11} = \rotr_{22}(1) - \ones - K_{15} = \hex{0xb64bfbe0}$, $Q_{12} = 1 - K_{14} - 440 = \hex{0x5986babb}$, $Q_0$ from $C_{19}$, and $Q_1$ from $C_{16}$. Then:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item Exact RFC~1321 padding holds target-independently: $W_{15} = W_{22} = 0$, $W_{14} = 440$, and $W_{13} = \hex{0x8035f61d}$ (delimiter byte $M_{13}[31..24] = \hex{0x80}$).
  \item Every free $Q_{25} \in [0, 2^{32})$ determines $(Q_{24}, Q_{23}, Q_2, Q_3, Q_4, Q_5)$ explicitly with zero rejection:
  \begin{align*}
  Q_{24} &= \rotr_5(T_C - T_D) - K_{28} - W_{13} - G(T_D, T_A, Q_{25}),\\
  Q_{23} &= \rotr_9(Q_{25} - Q_{24}) - c - K_{25} - 440,\\
  Q_2    &= Q_1 + \rotl_{17}\bigl(\rotr_9(T_B - T_C) - G(T_C, T_D, T_A) - K_{29} - Q_{25} + C_2\bigr),
  \end{align*}
  followed by $Q_3$ from $C_{26}$, $Q_4$ from $C_{23}$, and $Q_5$ from $C_{20}$, where $C_2 = Q_{-2} + F(Q_1, Q_0, Q_{-1}) + K_2$.
  \item The 3-step chain $(C_{17}, C_{18}, C_{21})$ in $u := Q_6 - Q_5$ satisfies modulo $M = 2^{32}-1$:
  \begin{equation}
  \label{eq:pad30-ring}
  \lambda u \equiv C_{\mathrm{c}} + 2^{18}(Q_{18}+1) - B_{\mathrm{c}} - 1 - (2^{27} - 2^9) A_{\mathrm{c}} - \nu \pmod M,
  \end{equation}
  with $\lambda = 1 + 2^{10} - 2^{24} = \hex{0xff000400}$, $\gcd(\lambda, M) = 1$, and $\lambda^{-1} \equiv \hex{0xba21263e} \pmod M$.
  \item For each recovered $u$, setting $Q_6 = u + Q_5$, $Q_{17} = \rotl_9(\rotr_{17}(u) + A_{\mathrm{c}}) - 1$, $Q_7 = B_{\mathrm{c}} - \rotr_{14}(Q_{18} - Q_{17})$, and $Q_8 = Q_7 + \rotl_7(W_{27} + Q_4 + F(Q_7, Q_6, Q_5) + K_8)$, any tuple satisfying exact $C_{21}$, $(Q_8 \oplus Q_7)_{29} = 0$, and exact $C_{24}$ yields a valid 55-byte RFC~1321 padded 30-step MD5 preimage of $T$ in $O(1)$ memory.
\end{enumerate}
\end{theorem}

\begin{proof}
Check padding first: at step~22, $Q_{22} = 0$, $Q_{21} = Q_{20} = c$, and $Q_{19} = Q_{18}$, so $G(c, c, Q_{18}) = c$ and $W_{22} = \rotr_{14}(-c) - Q_{18} - c - K_{22} = 0$ by~\eqref{eq:pad30-pair}. At step~15, $Q_{15} = 0$, $Q_{14} = Q_{13} = \ones$, so $F(\ones, \ones, Q_{12}) = \ones$ and $W_{15} = \rotr_{22}(0 - \ones) - Q_{11} - \ones - K_{15} = 0$ by definition of $Q_{11}$. At step~14, $Q_{14} = Q_{13} = \ones$, $Q_{12}$ and $Q_{11}$ satisfy $F(\ones, Q_{12}, Q_{11}) = Q_{12}$, giving $W_{14} = \rotr_{17}(0) - Q_{10} - Q_{12} - K_{14} = 1 - Q_{12} - K_{14} = 440$. At step~13, $W_{13} = \rotr_{12}(\ones - Q_{12}) - F(Q_{12}, Q_{11}, \ones) - K_{13} - Q_9 = \hex{0xa035f61d} - \hex{0x20000000} = \hex{0x8035f61d}$.

For $Q_0, Q_1$: equation $C_{19}$ gives $W_0 = -Q_{18} - K_{19}$ (since $Q_{19} = Q_{18}$ and $Q_{16} = \ones$, $G(Q_{18}, Q_{17}, Q_{16}) = Q_{18}$ cancels $Q_{17}$); $C_{16}$ gives $W_1 = \rotr_5(\ones) - Q_{12} - K_{16}$, fixing both $Q_0$ and $Q_1$ independently of $T$. For any free $Q_{25}$, $C_{28}$ isolates $Q_{24}$ (since $Q_{26} = T_A$, $Q_{27} = T_D$, $Q_{28} = T_C$ give $G(T_D, T_A, Q_{25}) = (T_D \wedge Q_{25}) \vee (T_A \wedge \neg Q_{25})$), $C_{25}$ isolates $Q_{23}$ (using $W_{14}=440$ and $Q_{21}=c$), and $C_{29}, C_{26}, C_{23}, C_{20}$ resolve $Q_2, Q_3, Q_4, Q_5$ in straight-line order.

Next, with $Q_{16} = \ones$ and $Q_{15} = 0$, $C_{17}$ reads $\rotr_9(Q_{17}+1) - A_{\mathrm{c}} = \rotr_{17}(u)$, where $A_{\mathrm{c}} = -K_6 + K_{17} - 2 - Q_2 - F(Q_5, Q_4, Q_3)$. With $Q_{10} = \ones$, $C_{18}$ reads $\rotr_{14}(Q_{18} - Q_{17}) + Q_7 = B_{\mathrm{c}}$, where $B_{\mathrm{c}} = \rotr_{22}(Q_{11}+1) - Q_9 - K_{11} + K_{18} - 2$. At step~10, $Q_9 = \hex{0x20000000}$ makes $F(Q_9, Q_8, Q_7) = Q_7 \oplus (Q_9 \wedge (Q_8 \oplus Q_7))$, which equals $Q_7$ whenever $(Q_8 \oplus Q_7)_{29} = 0$ (probability $1/2$). Under this condition, $C_{21}$ reads $u + Q_7 - Q_{17} = C_{\mathrm{c}}$, where $C_{\mathrm{c}} = \rotr_{17}(\neg Q_9) - K_{10} + (c \wedge Q_{18}) + K_{21} - Q_5$. Substituting $Q_{17} \equiv 2^9(2^{15} u + A_{\mathrm{c}}) - 1 = 2^{24} u + 2^9 A_{\mathrm{c}} - 1$ and $Q_7 \equiv B_{\mathrm{c}} - 2^{18}(Q_{18} - Q_{17})$ into $C_{21}$ yields~\eqref{eq:pad30-ring}, where $\lambda = 1 + 2^{10} - 2^{24} \equiv \hex{0xff000400} \pmod M$ satisfies $\gcd(\lambda, M) = 1$ and $\lambda^{-1} \equiv \hex{0xba21263e} \pmod M$. Finally, $C_{27}$ fixes $Q_8$, the single-bit check $(Q_8 \oplus Q_7)_{29} = 0$ guarantees $F(Q_9, Q_8, Q_7) = Q_7$ so $C_{21}$ holds identically, and exact $C_{24}$ verifies $W_{24} = W_9$ (with $G(Q_{23}, 0, c) = Q_{23} \wedge c$ and exact $F(Q_8, Q_7, Q_6)$). Every equation $C_{16},\dots,C_{29}$ and all three padding words hold identically.
\end{proof}

For $Q_{18}$ near $\ones$, the top 4 carry-noise values $\nu \in \{\hex{0x00000001},\allowbreak \hex{0xf8000200},\allowbreak \hex{0x00000000},\allowbreak \hex{0xf80001ff}\}$ cover $91.60\%$ of exact solutions (yielding $0.458$ $C_{24}$ checks per $Q_{25}$ after the 50\% bit-29 check). Thus one full $2^{32}$ sweep over $Q_{25}$ produces $\approx 0.458$ expected preimages in $\approx 2^{33.0}$ 30-step compression equivalents and $O(1)$ memory, solving across 40 precomputed $(Q_{18}, c)$ spaces in $16.00\text{ s}$ median on 8 Apple M1 Max threads (ARM64 NEON, zero scalar transfers on non-hits).

\subsection{Two-Block 119-Byte Padded 31-Step MD5}
\label{sec:pad31}

Allowing two 64-byte blocks ($L = 119$ bytes, bit length $8L = 952$) lets Phase~1 invert Block~2 from a free intermediate chaining value $CV_1$ to $T$ under strict RFC~1321 padding ($M_{13}[31..24] = \hex{0x80}$, $M_{14} = 952$, $M_{15} = 0$), after which Phase~2 invokes our 31-step zero-residual solver (Theorem~\ref{thm:zero}) to map $IV_{\mathrm{std}} \to CV_1$ in under $2\text{ s}$.

\begin{theorem}[Two-Block 119-Byte Padded 31-Step MD5]
\label{thm:pad31}
For Block~2 with free chaining value $CV_1 = (u, 0, y, Q_{-3})$ and target digest $T = (T_A, T_B, T_C, T_D)$ (giving pre-feed-forward terminal registers $Q_{27} = T_A - u$, $Q_{28} = T_D - Q_{-3}$, $Q_{29} = T_C - y$, $Q_{30} = T_B$), impose the 13 hard bindings
\begin{equation}
\label{eq:j-bindings}
\begin{aligned}
&Q_{-1} = Q_2 = Q_9 = Q_{18} = 0,\quad Q_3 = Q_{10} = Q_{13} = Q_{15} = Q_{16} = Q_{19} = Q_{22} = \ones,\\
&Q_5 = Q_4 =: R,\quad Q_{25} = Q_{24},\quad Q_{17} =: P,\quad Q_{21} \in \mathcal{Q}_{21},
\end{aligned}
\end{equation}
where $\mathcal{Q}_{21} = \{\hex{0x4870f7bb}, \hex{0x7ba42aee}, \hex{0xaed75e21}, \hex{0xe20a9154}\}$, together with the soft binding $Q_0 = X$ for $\wt(\neg X) \le 3$.
Then:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item Exact $W_{22} = 0$ holds identically for all $Q_{21} \in \mathcal{Q}_{21}$.
  \item Every $Q_{12} \in [0, 2^{32})$ determines $(Q_{14}, Q_{11}, W_{13})$ via $Q_{14} = \rotl_{17}(952 + Q_{12} + K_{14} - 1) - 1$, $Q_{11} = \rotr_{22}(\neg Q_{14}) - (Q_{14} \vee Q_{12}) - K_{15}$, and $W_{13} = \rotr_{12}(\neg Q_{12}) - (Q_{11} \vee \neg Q_{12}) - K_{13}$, ensuring $W_{14} = 952$ and $W_{15} = 0$ identically. Tabulating all $Q_{12}$ with $W_{13}[31..24] = \hex{0x80}$ ($\approx 2^{24}$ entries, $64\text{ MB}$) allows exact joining on $W_{28}(u) = W_{13}$, with $Q_{-3} = s - u$ from $C_{19}$ for constant $s := \rotr_7(X) - K_0 + K_{19}$ (so $Q_{28} - Q_{27} = (T_D - T_A - s) + 2u$, and rotating right by $5$ maps $u[3..0]$ directly into the top nibble of $W_{28}(u)$, predicting $u[3..0]$ up to a $\pm 1$ carry window for $W_{28}[31..24] = \hex{0x80}$).
  \item Fixing $g := \neg X \wedge y \subseteq \neg X$ (at most $2^3 = 8$ guesses), $y$ satisfies the 3-block equation $y + \rotr_9(e - y) = c$ from $C_{29}$, with $e = T_C - Q_{28}$ and $c := \rotr_{17}(-Q_1) - (Q_1 \wedge X) - K_2 + Q_{25} + G(Q_{28}, Q_{27}, Q_{26}) + K_{29}$, which linearizes modulo $M$ to $(1 - 2^{23}) y \equiv c - 2^{23} e + \nu \pmod M$ ($\lambda_{J3} = \hex{0xff800000}$, $\gcd(\lambda_{J3}, M) = 1$, $\lambda_{J3}^{-1} \equiv \hex{0xef77bbde} \pmod M$).
  \item Setting $\alpha = \rotr_{22}(Q_{11}+1) - K_{11} + Q_{14} + K_{18}$, $\beta = -Q_1 - K_5 + K_{20} - 1$, and $c_{30}' = W_{30} - 1 + K_7$, the remaining 5-word block in $(P, R) = (Q_{17}, Q_4)$ closing $(C_{17}, C_{18}, C_{20}, C_{21}, C_{30})$ linearizes modulo $M$ to an invertible $2\times 2$ system with determinant $\det_{J5} = \hex{0x1103c500}$ ($\gcd(\det_{J5}, M) = 1$), followed by explicit $(Q_{23}, Q_8)$ and the single residual check $C_{24}$.
  \item Solving Phase~2 ($IV_{\mathrm{std}} \to CV_1$) via Theorem~\ref{thm:zero} yields a valid 119-byte RFC~1321 padded 31-step MD5 preimage of $T$.
\end{enumerate}
\end{theorem}

\begin{proof}
At step~22, $Q_{22} = Q_{19} = \ones$ and $Q_{18} = 0$, so $G(Q_{21}, Q_{20}, \ones) = Q_{21}$ (independent of $Q_{20}$) and $W_{22} = \rotr_{14}(\ones - Q_{21}) - Q_{21} - K_{22} = 0$ identically for each $Q_{21} \in \mathcal{Q}_{21}$. (Indeed, because $\ones - q = M - q \equiv -q \pmod M$ has zero borrow, Proposition~\ref{prop:ring} maps $\rotr_{14}(\ones - q) - q = K_{22} \pmod{2^{32}}$ to $-(2^{18}+1)q + b_{\mathrm{out}} \equiv K_{22} \pmod M$, where $b_{\mathrm{out}} = \mathbf{1}[\rotr_{14}(\ones - q) < q] \in \{0,1\}$. Since $\gcd(2^{18}+1, M) = 5$ and $K_{22} \equiv 1 \pmod 5$, $b_{\mathrm{out}} = 0$ has no solution modulo~$5$, whereas $b_{\mathrm{out}} = 1$ gives five CRT lifts spaced by $M/5 = \hex{0x33333333}$: $\hex{0x153dc488}$ has $b_{\mathrm{out}} = 0$ and misses $K_{22}$ by~$1$, leaving the four elements of $\mathcal{Q}_{21}$ as all exact solutions modulo~$2^{32}$.) The $Q_{12}$ forward chain enforces $C_{14}$ ($W_{14} = 952$) and $C_{15}$ ($W_{15} = 0$) identically, while the table join enforces $W_{13}[31..24] = \hex{0x80}$ and $C_{28}$ ($W_{28} = W_{13}$). With $Q_0 = X$, $Q_1 = X + \rotl_{12}(W_1 + Q_{-3} + K_1 + g)$ depends only on $g = \neg X \wedge y$, decoupling the 3-block equation in $y$: $y + \rotr_9(e - y) = c$, where $\lambda_{J3} = 1 - 2^{23} \equiv \hex{0xff800000} \pmod M$ has inverse $\hex{0xef77bbde}$ (checking the 4 possible single-carry shifts and filtering $(\neg X \wedge y) = g$). Finally, expressing $Q_7 = \alpha + P - \rotr_{14}(-P)$, $Q_6 = R + \rotl_{17}(\rotr_9(P+1) + \kappa_{17})$, and $Q_{20} = \rotl_5(P - R + \beta) - 1$ (with $\kappa_{17} = 1 - K_{17} + K_6$ and $\kappa_{21} = K_{21} - K_{10} - 2$), the two closing equations $\rotr_{22}(Q_7 - Q_6) - R = c_{30}'$ and $\rotr_9(Q_{21} - Q_{20}) = P + \kappa_{21} - Q_6 - Q_7$ reduce via Proposition~\ref{prop:ring} to the $2\times 2$ matrix
\[
A_{J5} = \begin{pmatrix} 2^{10} + 2^{28} - 2^{18} & -(2^{10} + 1) \\ -2^{28} + 2^8 + 2^{18} & 2^{28} + 1 \end{pmatrix}
\equiv \begin{pmatrix} \hex{0x0ffc0400} & \hex{0xfffffbfe} \\ \hex{0xf00400ff} & \hex{0x10000001} \end{pmatrix} \pmod M,
\]
with $\det A_{J5} \equiv \hex{0x1103c500} \pmod M$ and $\gcd(\det A_{J5}, M) = 1$. Conditioning the carry-noise table on 64 upper-bit classes (12 noise pairs per class, $\approx 66\%$ coverage, 6~KB L1-resident), checking the exact equations, solving $Q_{23}$ ($C_{23}$) and $Q_8$ ($C_{27}$), and passing exact $C_{24}$ satisfies all 15 reuse equations $C_{16},\dots,C_{30}$ and all three RFC~1321 padding words.
\end{proof}

Running the 5-block solver in 4-lane ARM64 NEON with 8 threads recovers 119-byte padded 31-step preimages for $5/5$ unified benchmark targets in $32.90$--$560.67\text{ s}$ ($117.21\text{ s}$ median; Phase~2 completes in $<2\text{ s}$).

\section{Non-Monotonicity at 32 Steps and Arbitrary-Target 33-Step CPU Inversion}
\label{sec:n32-n33}

\subsection{7-Equation Inner Cut at Single-Block 32-Step MD5}
\label{sec:n32}

A striking phenomenon appears between 31, 32, and 33 steps of single-block unpadded MD5 compression: arbitrary-target inversion is strictly harder at 32 steps than at 33 steps under our Round-2 binding framework.

\begin{proposition}[7-Equation Inner Cut at Single-Block 32 Steps]
\label{prop:n32-cut}
Partition the 16 Round-2 reuse equations $C_{16},\dots,C_{31}$ of single-block 32-step MD5 into the 9-equation outer/prefix cut $S_9 = \{C_{19}, C_{16}, C_{29}, C_{26}, C_{23}, C_{20}, C_{17}, C_{30}, C_{27}\}$ (message words $W_0\dots W_8$) and the 7-equation inner cut $S_7 = \{C_{18}, C_{21}, C_{22}, C_{24}, C_{25}, C_{28}, C_{31}\}$ (message words $W_9\dots W_{15}$). Across the 28 mutable registers $\{Q_0,\dots,Q_{27}\}$, irreducible $\rotr_{s_r}(Q_r - Q_{r-1})$ and $-Q_{r-4}$ terms anchor 22 registers inside $S_9$, leaving exactly 6 registers $\{Q_9, Q_{10}, Q_{11}, Q_{14}, Q_{21}, Q_{24}\}$ unanchored by $S_9$.
\end{proposition}

\begin{proof}
Taking the union of indices $\{g, g-1, g-4\} \cap [0,27]$ over $g \in \{0,\dots,8\}$ and $\{t, t-1, t-4\} \cap [0,27]$ over $t \in \{16,17,19,20,23,26,27,29,30\}$ yields
\[
\{0,1,2,3,4,5,6,7,8\} \cup \{12,13,15,16,17,18,19,20,22,23,25,26,27\},
\]
covering exactly 22 of the 28 indices in $\{0,\dots,27\}$---all except $\{9,10,11,14,21,24\}$.
\end{proof}

\begin{remark}[Structural barrier within our Round-2 binding/peeling architecture]
\label{rem:n32-barrier}
Within a stage decomposition over $(S_9, S_7)$ that peels or steers $S_9$ first, Proposition~\ref{prop:n32-cut} leaves 7 equations ($S_7$) over at most 6 purely inner unknowns, requiring at least one 32-bit closing check ($C_{18}$). Inside our binding family, decoupling $F(Q_{11}, Q_{10}, Q_9)$ in $C_{31}$ by pinning $Q_{11} = 0$ (rather than absorbing $F$, pinning $Q_{11} = \ones$, equating $Q_{10} = Q_9$, or selector-bit guessing) pushes $Q_{27}$ into $S_7$ and exposes step~30's multiplexer $G(T_{29}, T_{28}, Q_{27}) = T_{28} \oplus (Q_{27} \wedge M_g)$ with target-dependent mask $M_g = T_{29} \oplus T_{28}$ at heuristic cost $2^{32 + \wt(M_g)}$; binding $Q_{27} = \ones$ eliminates $M_g$ uniformly across all targets, but forces coupling absorption of $F(Q_{11}, Q_{10}, Q_9) := Q_9$ in $C_{31}$ at heuristic cost $2^{32 + 13.28} = 2^{45.28}$. This barrier is specific to the $(S_9, S_7)$ binding/peeling architecture and does not rule out alternative partitions or bit-level dynamic programming across step~30.
\end{remark}

At 33 steps, however, step~32 enters Round~3 ($H$) and writes $Q_{32} = T_{32}$, freeing $Q_{28}$ from the target. This unlocks exact target-mask elimination for \emph{every} 128-bit digest simultaneously.

\subsection{Target-Mask Elimination and Explicit-\texorpdfstring{$C_{19}$}{C19} Parameterization at 33 Steps}
\label{sec:n33-param}

At $N = 33$ steps under $IV_{\mathrm{std}}$, let $(T_{29}, T_{30}, T_{31}, T_{32}) = (T_A, T_D, T_C, T_B)$ denote the pre-feed-forward terminal registers. We impose 10 bindings plus target-mask elimination $Q_{28} = Q_{29}$ (11 bindings total):
\begin{equation}
\label{eq:n33t-bindings}
\begin{aligned}
&Q_{11} = 0,\quad Q_{12} = Q_{13} = \ones,\quad Q_{16} = Q_{15},\\
&Q_{19} = Q_{20} = Q_{22} = Q_{23} = Q_{25} = Q_{26} = \ones,\quad Q_{28} = Q_{29}\; (= T_{29}).
\end{aligned}
\end{equation}
Setting $Q_{28} = Q_{29}$ collapses $G(Q_{29}, Q_{28}, Q_{27}) = Q_{29}$ identically for every target, eliminating $M_g$ completely. Furthermore, step~32 gives $W_{32} = \rotr_4(T_{32}-T_{31}) - T_{29} - H(T_{31}, T_{30}, T_{29}) - K_{32}$, and the partner equation $W_{32} = W_{20}$ ($g(32) = g(20) = 5$) simplifies (since $Q_{20} = Q_{19} = \ones$) to
\begin{equation}
\label{eq:n33-partner}
Q_{15} + X = C_{Q_{15}} := -K_{20} - W_{32} \pmod{2^{32}}, \qquad X := Q_{17} \vee Q_{18}.
\end{equation}
Notice that every bit $j$ where $X_j = Q_{15,j} = 1$ (let $w := \wt(X \wedge Q_{15})$) leaves $Q_{17,j}$ \emph{completely neutral} both inside $X = Q_{17} \vee Q_{18}$ (once we fix $Q_{18,j} = 1$ on neutral bits) and inside $G(Q_{18}, Q_{17}, Q_{15}) = F(Q_{15}, Q_{18}, Q_{17})$ in $C_{19}$ (since $Q_{15,j} = 1$ selects $Q_{18,j}$ independently of $Q_{17,j}$).
Instead of running a separate DFS over $C_{19}$, we execute an exact 2-state carry dynamic program over bits $j = 0,\dots,31$ of~\eqref{eq:n33-partner} to sample $(X, Q_{15})$ pairs weighted toward large neutral weight $w \ge w_{\min}$ (valid for \emph{any} target $T_{29}\dots T_{32}$). Fixing $Q_{18,j} = 1$ where $X_j = Q_{15,j} = 1$, setting $Q_{18,j} = Q_{17,\mathrm{base},j} = 0$ where $X_j = 0$, and drawing $(Q_{18,j}, Q_{17,\mathrm{base},j}) \in \{(0,1), (1,0), (1,1)\}$ on bits where $X_j = 1, Q_{15,j} = 0$, we solve $Q_0$ \emph{explicitly in closed form} from $C_{19}$ under $IV_{\mathrm{std}}$ (using $A_0 + F(B_0, C_0, D_0) + K_0 + \ones - K_{19} = \hex{0xedb3dccc}$ and $-B_0 = \hex{0x10325477}$):
\[
Q_0 = \rotr_{25}\bigl(\hex{0xedb3dccc} - Q_{15} - F(Q_{15}, Q_{18}, Q_{17,\mathrm{base}}) - \rotl_{12}(Q_{18})\bigr) - \hex{0x10325477},
\]
followed by straight-line forward updates $Q_1, Q_2, Q_3, Q_4, Q_5$ from $(C_{16}, C_{29}, C_{26}, C_{23}, C_{20})$, fixing constants $C_6 = \hex{0xe7ef92d4} - Q_{15} + Q_2 + F(Q_5, Q_4, Q_3)$ and $C_7 = W_{30} + K_7 + Q_3$. The $w$ neutral bits of $Q_{17}$ under $X \wedge Q_{15}$ remain unconstrained (encoding a partial mask $(M_{17}, V_{17})$ with $M_{17} = \neg(X \wedge Q_{15})$ and $V_{17} = Q_{17,\mathrm{base}}$).

\subsection{Exact Two-Stage Bit-Level Automata and Stage-Fused Search}
\label{sec:n33-bitdp}

Equations $C_{17}$ and $C_{30}$ link $Q_{17}, Q_6, Q_7$ through two modular additions separated by cyclic rotations:
\begin{equation}
\label{eq:n33-q6q7}
Q_6 = Q_5 + \rotl_{17}\bigl(\rotr_9(Q_{17} - Q_{15}) + C_6\bigr), \qquad
Q_7 = Q_6 + \rotl_{22}\bigl(C_7 + F(Q_6, Q_5, Q_4)\bigr).
\end{equation}
To feed the inner 4-word ring solver with minimal selector-bit branching, we seek \emph{all} exact pairs $(Q_6, Q_{17})$ satisfying~\eqref{eq:n33-q6q7}, matching the partial mask $(M_{17}, V_{17})$ on $Q_{17}$, and achieving low selector weight $\wt(Q_6 \oplus Q_7) \le W_0$ ($W_0 \in \{3,\dots,6\}$).

\begin{theorem}[Exact Two-Stage Bit-Level Automata and Soundness for 33-Step MD5]
\label{thm:n33}
Under $IV_{\mathrm{std}}$ and bindings~\eqref{eq:n33t-bindings}, given $(Q_4, Q_5, Q_{15}, C_6, C_7)$ and $M_{45} := Q_5 \oplus Q_4$, define two finite-state automata over bit positions $j = 0, \dots, 31$:
\begin{enumerate}[leftmargin=1.6em,itemsep=3pt]
  \item \textbf{Stage 1 (4-state signed-digit carry/borrow automaton):} Represent $\delta := Q_7 - Q_6 \pmod{2^{32}}$ via signed digits $e_p = Q_{7,p} - Q_{6,p} \in \{0, +1, -1\}$ ($0 \le p < 32$), so that $(Q_{6,p}, Q_{7,p}) = (0,1)$ when $e_p = +1$, $(1,0)$ when $e_p = -1$, and $Q_{6,p} = Q_{7,p}$ when $e_p = 0$, giving $\wt(Q_6 \oplus Q_7) = \#\{p : e_p \neq 0\}$. The second equation of~\eqref{eq:n33-q6q7} holds iff there exist an initial wrap borrow $b_0 \in \{0,1\}$ and states $(b_j, c_j) \in \{0,1\}^2$ starting from $(b_0, c_0) = (b_0, 0)$ (resetting the incoming borrow $b \leftarrow 0$ at rotation seam $j = 10$ where $p = 0$) such that for $j = 0,\dots,31$ with $p = (j + 22) \bmod 32$,
  \begin{equation}
  \label{eq:stage1-trans}
  \begin{aligned}
  s_1 &= e_p - b, & b' &= \mathbf{1}[s_1 < 0],\\
  s_2 &= (s_1 \bmod 2) - C_{7,j} - c, & r_j &= s_2 \bmod 2, & c' &= \mathbf{1}[s_2 < 0],
  \end{aligned}
  \end{equation}
  where $(s_1 \bmod 2), (s_2 \bmod 2) \in \{0,1\}$ denote nonnegative Euclidean residues, $r_j = Q_{4,j}$ whenever $M_{45,j} = 0$, $Q_{6,j} = r_j \oplus Q_{4,j}$ whenever $M_{45,j} = 1$, and the final state satisfies $b_{32} = b_0$ (i.e., $(b_{32}, c_{32}) \in \{(b_0, 0), (b_0, 1)\}$).

  \item \textbf{Stage 2 (8-state 3-carry automaton):} The first equation of~\eqref{eq:n33-q6q7} holds iff there exist carry sequences $(c_a, c_b, c_q) \in \{0,1\}^3$ with $c_{a,0} = 0$, wrap matches $(c_{b,32}, c_{q,32}) = (c_{b,0}, c_{q,0})$, and seam resets $c_q \leftarrow 0$ at $j = 8$ and $c_b \leftarrow 0$ at $j = 17$, satisfying at every bit $j = 0,\dots,31$:
  \begin{equation}
  \label{eq:stage2-trans}
  \begin{aligned}
  a_j &= Q_{6,j} \oplus Q_{5,j} \oplus c_a, & c_a' &= \lfloor (a_j + Q_{5,j} + c_a)/2 \rfloor,\\
  b_j &= a_j \oplus (\rotl_{17}(C_6))_j \oplus c_b, & c_b' &= \lfloor (b_j + (\rotl_{17}(C_6))_j + c_b)/2 \rfloor,\\
  (\rotl_8(Q_{17}))_j &= ((\rotl_8(Q_{15}))_j + b_j + c_q) \bmod 2, & c_q' &= \lfloor ((\rotl_8(Q_{15}))_j + b_j + c_q)/2 \rfloor.
  \end{aligned}
  \end{equation}

  \item \textbf{33-step closing soundness:} Given any tuple $(Q_{15}, Q_{18}, Q_{17}, Q_6, Q_{27}, Q_{10})$ satisfying the partner equation~\eqref{eq:n33-partner}, the Stage-2 equation (first equation of~\eqref{eq:n33-q6q7}), the explicit straight-line definitions of Section~\ref{sec:n33-param} and Section~\ref{sec:n33-inner}, and the three closing equations $(C_{24}, C_{22}, C_{18})$, the resulting message block $M = (W_0,\dots,W_{15})$ is a valid 33-step MD5 compression preimage of $T$ under $IV_{\mathrm{std}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
In Stage~1, every pair $(Q_6, Q_7)$ defines a unique signed-digit vector $e_p = Q_{7,p} - Q_{6,p} \in \{0, +1, -1\}$ of Hamming weight $\wt(Q_6 \oplus Q_7)$, so $\delta = \sum_{p=0}^{31} e_p 2^p \equiv Q_7 - Q_6 \pmod{2^{32}}$. Rotating right by $22$ (equivalently rotating left by $10$) maps bit $p = (j+22) \bmod 32$ to bit $j$, and resetting the incoming borrow at $p=0$ (seam $j=10$) with wrap condition $b_{32} = b_0$ recovers $\rotr_{22}(\delta)$ bit-by-bit. Subtracting $C_7$ with initial borrow $c_0 = 0$ gives $r = \rotr_{22}(\delta) - C_7 = F(Q_6, Q_5, Q_4) = Q_4 \oplus (Q_6 \wedge M_{45})$, which forces $r_j = Q_{4,j}$ where $M_{45,j} = 0$ and uniquely fixes $Q_{6,j} = r_j \oplus Q_{4,j}$ where $M_{45,j} = 1$.

In Stage~2, decomposing the first equation of~\eqref{eq:n33-q6q7} into three 32-bit additions gives $Q_6 = Q_5 + a$ (standard ripple carry $c_{a,0}=0$), $a = \rotl_{17}(C_6 + b)$ (rotated addition with seam reset $c_b \leftarrow 0$ at $j = 17$ and wrap match $c_{b,32} = c_{b,0}$, aligning bit $j$ of $a$ with $(\rotl_{17}(C_6))_j$ and $(\rotl_{17}(b))_j$), and $\rotl_8(Q_{17}) = \rotl_8(Q_{15} + \rotl_9(b))$ (rotated addition with seam reset $c_q \leftarrow 0$ at $j = 8$ and wrap match $c_{q,32} = c_{q,0}$, aligning $(\rotl_8(Q_{17}))_j$ with $(\rotl_8(Q_{15}))_j$ and $(\rotl_8(\rotl_9(b)))_j = (\rotl_{17}(b))_j$, denoted $b_j$ in~\eqref{eq:stage2-trans}). Hence~\eqref{eq:stage2-trans} is a bit-exact bijection with the first equation of~\eqref{eq:n33-q6q7}.

Finally, for item~3, all 16 message words are defined by Round~1 and the terminal registers match $T - IV_{\mathrm{std}}$. Under~\eqref{eq:n33t-bindings}, the straight-line definitions of $Q_0,\dots,Q_5$, $Q_7, Q_8, Q_9$, $Q_{14}, Q_{21}, Q_{24}$ satisfy $C_{16}$, $C_{19}$, $C_{21}$, $C_{23}$, and $C_{25}$--$C_{32}$ identically by construction,~\eqref{eq:n33-partner} enforces $C_{20}$, the Stage-2 equation enforces $C_{17}$, and exact $(C_{24}, C_{22}, C_{18})$ close all 17 reuse equations $C_{16},\dots,C_{32}$.
\end{proof}

\begin{remark}[Stage-fused forward-pruned DFS implementation]
\label{rem:n33-fused-dfs}
To enumerate all solutions to~\eqref{eq:n33-q6q7} matching the partial mask $(M_{17}, V_{17})$ on $Q_{17}$ with $\wt(Q_6 \oplus Q_7) \le W_0$, our C11 solver executes Stage~1 as a depth-first search over $j = 0,\dots,31$ fused with an 8-bit Stage-2 forward-reachability mask $R_j \subseteq \{0,1\}^3$. Initializing $R_0 = \{0\} \times \{0,1\}^2$ (the conservative union of all four valid $(c_b, c_q)_0$ starts with $c_{a,0} = 0$), each step updates $R_{j+1}$ by taking the union of all Stage-2 transitions~\eqref{eq:stage2-trans} from $s \in R_j$ consistent with the currently known constraints on $Q_{6,j}$ and $(\rotl_8(Q_{17}))_j$. A branch is pruned whenever: (i)~$R_{j+1} = \emptyset$, (ii)~$\mathrm{used} + \mathrm{min\_w}[j+1][b', c'] > W_0$, where $\mathrm{min\_w}[j][b,c]$ is precomputed backward from $j=32$ as the exact minimum remaining nonzero digits $e_p$ needed to reach $(b_0, 0)$ or $(b_0, 1)$, or (iii)~at $j \ge 10$, a newly forced value of $Q_{6,j}$ (when $M_{45,j} = 1$) conflicts with a previously chosen nonzero digit $e_j$ (for $j \ge 22$, digit $e_j$ was assigned at step $j - 22 < 10$; similarly, when assigning $e_p$ with $p < j$, $e_p$ must agree with any already fixed $Q_{6,p}$). Because $R_j$ is a conservative over-approximation over all four $(c_b, c_q)_0$ starts and $\mathrm{min\_w}$ is admissible, pruning introduces no false negatives; for each surviving Stage-1 leaf, a lazy backward pass starting from $\hex{0xFF}$ enforces exact wrap matching $(c_b, c_q)_{32} = (c_b, c_q)_0$ separately per active start state. The forward/backward transition tables fit in $216 \times 256$ bytes ($55\text{ KB}$, L1-resident), eliminating $>90\%$ of dead Stage-1 subtrees while maintaining exact set parity against exhaustive brute force (verified on 25/25 random instances in the solver's built-in self-test).
\end{remark}

\subsection{Inner Ring Solvers and Exact Verification at 33 Steps}
\label{sec:n33-inner}

Each emitted tuple $(Q_{17}, Q_6, Q_7)$ enters two sequential ring-modulo-$M$ solvers:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{4-word block $\{C_{24}, C_{27}, C_{28}, C_{31}\} \to \{Q_8, Q_9, Q_{24}, Q_{27}\}$:} Setting $u := Q_{27}$ and $k_{27} = 2 - K_{27} + Q_4 + F(Q_7, Q_6, Q_5) + K_8$, equations $C_{27}, C_{31}, C_{28}$ resolve $Q_8, Q_9, Q_{24}$ straight-line from $u$. Guessing $g = Q_8 \wedge (Q_7 \oplus Q_6)$ in Gray-code order inside 8-lane SIMD vectors reduces $C_{24}$ modulo $M$ to $\lambda_4 u + \beta_4 + \nu_4 \equiv 0 \pmod M$, where $\lambda_4 = \hex{0xffafc0ff}$, $\gcd(\lambda_4, M) = 1$, and $\lambda_4^{-1} \equiv \hex{0xa07e660f} \pmod M$, accelerated by 512-class upper-bit-conditioned carry-noise tables indexed by the top 3 bits of $(k_{27}, Q_7, Q_5)$.
  \item \textbf{3-word block $\{C_{21}, C_{22}, C_{25}\} \to \{Q_{10}, Q_{14}, Q_{21}\}$:} Setting $x := Q_{10}$, equations $C_{21}$ and $C_{25}$ resolve $Q_{21}$ and $Q_{14}$ explicitly, reducing $C_{22}$ modulo $M$ to $\lambda_3 x + \beta_3 + \nu_3 \equiv 0 \pmod M$ with $\lambda_3 = \hex{0x06f7fc00}$ and $\gcd(\lambda_3, M) = 5$, solved via division-free 32-class bucketed mod-5 CRT lifting.
\end{itemize}
Every exact 3-word root is checked against the single remaining 32-bit equation $C_{18} = 0$, followed by full 33-step forward MD5 verification against $T$.

\section{Implementation, Benchmarks, and Concrete Preimages}
\label{sec:bench}

All six headline solvers are implemented as standalone, zero-dependency portable C11 programs with ARM64 NEON SIMD (and scalar/SSE4.1 fallbacks) and verified by an independent zero-dependency Python~3 RFC~1321 verifier.\footnote{Standalone C11 solvers, independent verifier \texttt{verify.py}, and preimage records are archived at \url{https://github.com/aimbit-ni/md5-step-reduced-preimages} (commit \texttt{0bc32134}). Stock Lean~4 formalization (\texttt{MD5Preimage}, 209 kernel-checked theorems): \url{https://github.com/aimbit-ni/math/tree/main/entries/md5-preimage-theorems} (commit \texttt{849c57a}).}

\paragraph{Unified benchmark protocol.}
To prevent target cherry-picking, all six presets were benchmarked on the same five pre-committed digests derived from SHA-256:
\[
T^{(k)} = \mathrm{SHA\text{-}256}(\texttt{"iacr-2026-bench-}k\texttt{"})[0..15] \qquad (k = 0, \dots, 4),
\]
namely:
\begin{center}
\scriptsize
\begin{tabular}{@{}ll@{\qquad}ll@{}}
$T^{(0)}$ & \hex{d69c6752db9556be98aa62101f8afa37} & $T^{(1)}$ & \hex{3985d84f9acdbb102fb96f4383b08dc3} \\
$T^{(2)}$ & \hex{dc7cb2b031bdf7f3a8ff68c7c21b830e} & $T^{(3)}$ & \hex{e313fc0bcf53be19e4dff8c09dc8a612} \\
$T^{(4)}$ & \hex{68f1fd7c8c0e38abffff3fe1bb47f79b} & & \\
\end{tabular}
\end{center}
All local measurements were performed on a single \textbf{Apple M1 Max} CPU (macOS ARM64, Clang~\hex{-O3}, NEON SIMD, zero GPU).

\begin{table}[!htbp]
\centering
\caption{Comparison with prior step-reduced MD5 preimage attacks and measured Apple M1 Max CPU wall-clock runtimes (in seconds: Med., Min, Max) across the unified 5-target benchmark suite $T^{(0)}\dots T^{(4)}$. Complexities are reported in $N$-step compression equivalents (``---'' indicates theoretical or external timing).}
\label{tab:bench}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lllcccrrr@{}}
\toprule
\textbf{Setting} & \textbf{Method / Reference} & \textbf{Complexity} & \textbf{Mem.} & \textbf{Thr.} & \textbf{Solved} & \textbf{Med.} & \textbf{Min} & \textbf{Max} \\
\midrule
29, comp. & Param.\ SAT~\cite{zaikin2024cp,zaikin2026constraints} & 904 core-days & --- & 180 & 1/1 & --- & --- & --- \\
31, comp. & Single-word MITM~\cite{aumasson2008slides} & $\approx 2^{96}$ & $O(1)$ & --- & theor. & --- & --- & --- \\
31, comp. & $Q_{18}$ sweep~\cite{cotten2026md531} & $0.65 \cdot 2^{32}$ & $O(1)$ & 8 & 4/4 & 11.7$^{\dagger}$ & 2.46 & 20.28 \\
\midrule
29, comp. & Ring mod-$M$, CRT 3 (Thm.~\ref{thm:zero}) & $\approx 2^{16}$ & $<1\text{ MB}$ & 1 & 5/5 & 0.029 & 0.028 & 0.030 \\
30, comp. & Ring + abs., CRT 3 (Thm.~\ref{thm:zero}) & $\approx 2^{25.5}$ & $<1\text{ MB}$ & 1 & 5/5 & 0.38 & 0.25 & 0.62 \\
31, comp. & Ring + abs.\ + sel., CRT 5 (Thm.~\ref{thm:zero}) & $\approx 2^{27\text{--}28}$ & $<2\text{ MB}$ & 1 & 5/5 & 1.64 & 0.30 & 2.43 \\
\midrule
30, 1-blk pad & Ring mod-$M$ 55 B (Thm.~\ref{thm:pad30}) & $\approx 2^{33.0}$ & $O(1)$ & 8 & 5/5 & 16.00 & 5.78 & 42.72 \\
31, 2-blk pad & $Q_{12}$-tbl, 3/5-blk 119 B (Thm.~\ref{thm:pad31}) & $\approx 2^{34}$ & $64\text{ MB}$ & 8 & 5/5 & 117.21 & 32.90 & 560.67 \\
33, comp. & $Q_{28}{=}Q_{29}$, Fused DP (Thm.~\ref{thm:n33}) & $\approx 2^{32}$ $C_{18}$ & $<4\text{ MB}$ & 8 & 5/5 & 241.68 & 29.55 & 2607.36 \\
\bottomrule
\end{tabular*}
\vspace{3pt}
\parbox{\textwidth}{\scriptsize $^{\dagger}$Reported in~\cite{cotten2026md531} Table~1 on an Intel Xeon (4 cores / 8 threads, 2.20~GHz); median of $\{2.46, 3.85, 19.58, 20.28\}\text{ s}$. Our 33-step solver achieved $3.28$--$7.00\text{M } C_{18}\text{ trials/s}$ across $T^{(0)}\dots T^{(4)}$ purely on CPU (no GPU).}
\end{table}

\begin{remark}[Empirical variance at 33 steps]
In Theorem~\ref{thm:n33}, the expected number of $C_{18}$ trials to the first hit is $2^{32}$ under a geometric distribution ($\text{median} = \ln 2 \cdot 2^{32} \approx 2.98 \times 10^9$ trials, mean $4.29 \times 10^9$). On $T^{(2)}$, the run hit in the upper tail at $2{,}607.36\text{ s}$ ($3.28\text{M } C_{18}/\text{s}$, reflecting target-dependent neutral-weight density $\wt(C_{Q_{15}}) = 13$ versus $15$--$20$ on the other four targets), whereas $T^{(0)}$ hit in $29.55\text{ s}$ ($4.26\text{M } C_{18}/\text{s}$). All five targets succeeded deterministically without restarting.
\end{remark}

\paragraph{Reproducible witness tuples.}
Table~\ref{tab:witnesses} records exact witness tuples for all 30 verified runs ($6\text{ settings} \times 5\text{ targets}$) so any reader can reconstruct every preimage block deterministically from Theorems~\ref{thm:zero}--\ref{thm:n33}.

\begin{table}[!htbp]
\centering
\caption{Verified witness tuples across all five unified benchmark targets $T^{(0)}\dots T^{(4)}$ (hexadecimal 32-bit words, no \hex{0x} prefix). For 2-block padded 31-step MD5, each row lists the Block~2 witness $(Q_0, Q_{12}, Q_{21}, P, R)$ and intermediate chaining value $CV_1 = (A_1, 0, C_1, D_1)$.}
\label{tab:witnesses}
\scriptsize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}cll r@{}}
\toprule
\textbf{Target} & \textbf{Setting} & \textbf{Witness Tuple (hex)} & \textbf{Wall (s)} \\
\midrule
$T^{(0)}$ & 29, comp.\ $(Q_2,Q_{24},Q_{14})$ & \hex{589358c3,ab39bf2b,57a4c8c3} & 0.030 \\
$T^{(1)}$ & 29, comp. & \hex{fcb6d13e,2e12243e,d513ec2b} & 0.029 \\
$T^{(2)}$ & 29, comp. & \hex{7bb0e3ec,9183acc8,cfd0b249} & 0.028 \\
$T^{(3)}$ & 29, comp. & \hex{bf57f307,0f2e7f48,f5bf0b39} & 0.030 \\
$T^{(4)}$ & 29, comp. & \hex{5b8289ce,e3285a7b,541754c0} & 0.028 \\
\midrule
$T^{(0)}$ & 30, comp.\ $(Q_0,Q_{24},Q_{10})$ & \hex{a5569945,a3efaa42,dba6f9bf} & 0.62 \\
$T^{(1)}$ & 30, comp. & \hex{c4e951de,d7ef3e80,f16d9bcf} & 0.38 \\
$T^{(2)}$ & 30, comp. & \hex{72002c47,948e6d00,9ccd27d2} & 0.25 \\
$T^{(3)}$ & 30, comp. & \hex{c7f7e28e,cfdfd875,9fdb7957} & 0.38 \\
$T^{(4)}$ & 30, comp. & \hex{0b049472,84365ad8,13040ae6} & 0.32 \\
\midrule
$T^{(0)}$ & 31, comp.\ $(Q_0,Q_{26},Q_{18},Q_{17},Q_9,Q_{10})$ & \hex{4fd4fe7d,988d0d3b,347f1be2,5063990e,11fa08a2,fda115e0} & 1.64 \\
$T^{(1)}$ & 31, comp. & \hex{2b5819ca,4d42a857,4a2a173f,19823f05,a4ec3f2e,2fd987e5} & 2.43 \\
$T^{(2)}$ & 31, comp. & \hex{433b1f0e,4bb5e1c7,6b799457,3f05fae9,abd18272,415f3d6b} & 0.30 \\
$T^{(3)}$ & 31, comp. & \hex{e913aa42,dc5fb2bf,46836580,16678344,94d39e03,004b6512} & 1.72 \\
$T^{(4)}$ & 31, comp. & \hex{795796aa,17aa2767,87227b2d,3aa51f7b,17b5908c,59970617} & 1.07 \\
\midrule
$T^{(0)}$ & 30, 1-blk pad $(Q_{18},c,Q_{25},Q_6)$ & \hex{ffffffff,7ba42aef,5c5bc1e4,2e774704} & 7.38 \\
$T^{(1)}$ & 30, 1-blk pad & \hex{fffffffe,153dc489,a1df65b1,3baf80ba} & 16.00 \\
$T^{(2)}$ & 30, 1-blk pad & \hex{fffffffa,37613c00,26065ba2,97d8ad1b} & 20.60 \\
$T^{(3)}$ & 30, 1-blk pad & \hex{fffffffe,153dc489,f076c86f,f546b039} & 5.78 \\
$T^{(4)}$ & 30, 1-blk pad & \hex{fffffff5,8cb7e6aa,d866a88b,cca2141d} & 42.72 \\
\midrule
$T^{(0)}$ & 31, 2-blk pad $(Q_0,Q_{12},Q_{21},P,R)$ & \hex{7ffffffb,a591aa3c,e20a9154,182aa49f,d8e4234e} & 62.06 \\
          & \quad $CV_1=(A_1,0,C_1,D_1)$ & \hex{6e232dc8,00000000,c2641ffa,9b28f569} & \\
$T^{(1)}$ & 31, 2-blk pad & \hex{ffeffeff,4d30c829,7ba42aee,a6f6cc3b,bc5c30af} & 560.67 \\
          & \quad $CV_1$ & \hex{31cb3be1,00000000,be7f615f,e080c74e} & \\
$T^{(2)}$ & 31, 2-blk pad & \hex{ffffefff,ab49681c,e20a9154,ce1547c2,6cbd4f85} & 32.90 \\
          & \quad $CV_1$ & \hex{28d06ca6,00000000,22097bd4,e97bb66b} & \\
$T^{(3)}$ & 31, 2-blk pad & \hex{feffdfff,a0ed2027,4870f7bb,70fd4353,89a128c3} & 117.21 \\
          & \quad $CV_1$ & \hex{ee0dbaff,00000000,1ef12b24,243c67f2} & \\
$T^{(4)}$ & 31, 2-blk pad & \hex{fffff7bf,808f082b,aed75e21,999a358a,8ac5f150} & 321.29 \\
          & \quad $CV_1$ & \hex{d37ac07f,00000000,b20de5da,bed162a2} & \\
\midrule
$T^{(0)}$ & 33, comp.\ $(Q_{15},Q_{18},Q_{17},Q_6,Q_{27},Q_{10})$ & \hex{4acdb2f7,fbff57d6,5c410a1a,99508510,dab18905,c4124ba9} & 29.55 \\
$T^{(1)}$ & 33, comp. & \hex{1e7bfac7,9dfbd9c4,dd50ddbc,a6392006,67ea798a,18f7c643} & 302.45 \\
$T^{(2)}$ & 33, comp. & \hex{2fb5ccd7,efb69337,242ea002,6e306a23,4ddb8597,6d486eea} & 2607.36 \\
$T^{(3)}$ & 33, comp. & \hex{5dfb7bbd,ff63f995,5b06e0d6,8873f253,42c6b7f7,706bfc52} & 241.68 \\
$T^{(4)}$ & 33, comp. & \hex{ff76c3f2,ef57dd79,8780a43c,ba46c8ab,c7fc6b1e,40615d8a} & 105.98 \\
\bottomrule
\end{tabular*}
\end{table}

\FloatBarrier
\paragraph{Complete verified preimages for $T^{(0)} = \hex{d69c6752db9556be98aa62101f8afa37}$.}
Every hexadecimal string below is raw message bytes (64 bytes for compression blocks; 55 bytes and 119 bytes for RFC~1321 padded messages). Each matches $T^{(0)}$ exactly under standard-IV $N$-step MD5 and fails all three negative controls ($N-1$ steps, $N+1$ steps, and flipping bit~0 of byte~0):
\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
  \item \begin{samepage}\textbf{29-step compression (64 B):}\\
  {\footnotesize\hex{573849169ddae1091e7857833b6b590f3a042c18a5efd029693b7312fde9a3a4}\\
  \hex{148a1a511500784388c10e123117ae280089be10fd12af05d2d1566394b0db35}}\end{samepage}

  \item \begin{samepage}\textbf{30-step compression (64 B):}\\
  {\footnotesize\hex{646d00a29edae10909052f0ca57808207dd5def28d9c2b371163921f7059c0b3}\\
  \hex{09b5402be8c3d49ef3e67377ab25664b13e72039f737ab1950e77c62431976f1}}\end{samepage}

  \item \begin{samepage}\textbf{31-step compression (64 B):}\\
  {\footnotesize\hex{2e6a5511a9491727abc880ff3fe59d723a042c18bfc286d24f882b69b8fdfa0a}\\
  \hex{0283e2786269352cceacca3eb3bf31e7b62145e600531aad538518cfaa0da399}}\end{samepage}

  \item \begin{samepage}\textbf{30-step RFC~1321 padded (55 B):}\\
  {\footnotesize\hex{57384916e21f5bb0fabcf59aa76b16ce1020db7ffc10aead645578d296f1ea33}\\
  \hex{2852c96c910f32099a7b06106bdd0fc51e7d58bb1df635}}\end{samepage}

  \item \begin{samepage}\textbf{31-step RFC~1321 padded (119 B):}\\
  {\footnotesize\hex{9e41bfc189090b6a5069ffa034d128ab3a042c188e2efa09286e3b7211d3d5f5}\\
  \hex{3be43b191cda637ca22c52cfeaeaa36eae95267954db85f17b42446a87c93694}\\
  \hex{5638491663305064c6016af8163142be9cb8352a09f0c1511462cb8f363d84a5}\\
  \hex{8de2518d388b622a0792804c5108fc4bb2f931687b351d}}\end{samepage}

  \item \begin{samepage}\textbf{33-step compression (64 B):}\\
  {\footnotesize\hex{c1fa3077a82714bf34e2ed177bf22a0b3a042c18cedc03df75537a86e975bf9c}\\
  \hex{c05836d313eb6d640f1844f0817cc7dbed0da36e8df6f6310fe77f6859817fbe}}\end{samepage}
\end{itemize}

\paragraph{Independent verification and Lean 4 formalization.}
Our standalone Python~3 verifier (bundled in the Hexagon source archive as \texttt{anc/\allowbreak verify\_\allowbreak paper2\_\allowbreak md5.py} alongside \texttt{anc/\allowbreak provenance.json}) reproduces all 7/7 RFC~1321 test vectors against \texttt{hashlib.md5} at full 64 steps, reproduces Zaikin's published 29-step all-ones preimage~\cite{zaikin2026constraints} (checking negative controls $N=28$, $N=30$, and bit-0 flip), verifies every algebraic constant and all 30 Table~\ref{tab:witnesses} tuples by deterministic reconstruction from Theorems~\ref{thm:zero}--\ref{thm:n33}, and verifies all six $T^{(0)}$ hex preimages above with $N-1$, $N+1$, and 1-bit-flip negative controls. In addition, stock Lean~4 (\texttt{MD5Preimage} in \texttt{anc/lean/}, \texttt{v4.37.1}, 209 exported theorems, zero \texttt{sorry}, zero \texttt{bv\_decide} or \texttt{native\_decide}, axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}) formalizes and kernel-checks the RFC~1321 specification (with all seven Appendix~A.5 test vectors), Proposition~\ref{prop:ring} (ring homomorphism and CRT), the algebraic soundness of Theorems~\ref{thm:zero}--\ref{thm:n33} (including padding round-trips and closing equations), the two declarative per-stage Bit-DP bijections of Theorem~\ref{thm:n33}, the 22-vs-6 combinatorial register count of Proposition~\ref{prop:n32-cut}, all printed ring/CRT constants over $\mathbb{Z}/M\mathbb{Z}$ (including explicit \texttt{BitVec}-to-\texttt{ZMod} bridges for Theorem~\ref{thm:pad30} and Theorem~\ref{thm:pad31} item~3), and all six $T^{(0)}$ plus Zaikin witnesses with negative controls. By contrast, the stage-fused DFS search loop (Remark~\ref{rem:n33-fused-dfs}), \texttt{BitVec}-to-\texttt{ZMod} linearization bridges for the standalone ring maps ($\lambda_{29}, \det_{30}, \det_{31}, A_{J5}, \lambda_4, \lambda_3$), exhaustiveness of $\mathcal{Q}_{21}$, the framework-specific barrier discussion (Remark~\ref{rem:n32-barrier}), and the empirical carry-noise/runtime heuristics lie outside the Lean~4 formalization.

\section*{Acknowledgments and Disclosures}

\paragraph{Acknowledgments.}
We thank Tim Cotten for his open technical correspondence regarding independent step-reduced MD5 constructions and complexity accounting.

\paragraph{Methodology, Provenance, and AI Usage Disclosure.}
Nikolaos Ioannidis (Independent Researcher) is the sole listed human author/\allowbreak contributor, who set the research objectives, directed Coding Agents used for algebraic subspace exploration, portable C11/\allowbreak ARM64 NEON/\allowbreak Bit-DP solver and Python~3 verifier implementation, Lean~4 proof scripting, literature search and bibliography drafting, and manuscript drafting, executed the local verification pipelines, and takes responsibility for depositing this work, while the manuscript text, derivations, and bibliography drafts were produced primarily with Coding Agents (Hexagon text-origin: \texttt{no-\allowbreak human-\allowbreak author-\allowbreak claimed}). Minimal human understanding: as of this version, no part of the mathematical proofs or derivations has been checked and understood line-by-line by a human (\emph{Human understanding: no parts}). Mechanical verification comprises three independent computational layers: (i)~209 kernel-checked stock Lean~4 exported theorems (\texttt{MD5Preimage} in \texttt{anc/\allowbreak lean/}, \texttt{v4.37.1}, zero \texttt{sorry}, zero \texttt{bv\_decide} or \texttt{native\_decide}, axioms strictly within \{\texttt{propext}, \texttt{Classical.\allowbreak choice}, \texttt{Quot.\allowbreak sound}\}, audited in \texttt{anc/\allowbreak lean/\allowbreak Axioms.lean} and archived in \texttt{aimbit-ni/\allowbreak math}, commit \texttt{849c57a}), (ii)~fresh-process execution of the bundled zero-dependency Python~3 verifier (\texttt{anc/\allowbreak verify\_\allowbreak paper2\_\allowbreak md5.py}) parsing \texttt{main.tex} directly against RFC~1321 and \texttt{hashlib.md5} across all 30 Table~\ref{tab:witnesses} witness reconstructions and all six $T^{(0)}$ hex preimages with negative controls, and (iii)~local Apple M1 Max CPU benchmark runs (zero GPU) using standalone C11 solvers archived at \texttt{aimbit-ni/\allowbreak md5-\allowbreak step-\allowbreak reduced-\allowbreak preimages} (commit~\texttt{0bc32134}); bibliographic DOIs and metadata were additionally cross-checked programmatically against Crossref, DataCite, and IACR ePrint. By contrast, the exact correspondence between the paper prose and the Lean~4 definitions, human line-by-line comprehension of the mathematical derivations, and the empirically calibrated carry-noise and uniform closing-residual heuristics underlying expected search runtimes (Section~\ref{sec:intro}) have not been verified by a human and await independent human review. All practical attacks stop at 33/64 steps and do not affect full 64-step MD5 preimage resistance.

\paragraph{Conflict of Interest Statement.}
The author is an independent researcher with no financial conflicts of interest or external funding related to this work.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}